%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\kiwirunningheads

\kiwititle{Unimodality in four variables}{Unimodality of Gorenstein Hilbert functions in four variables}
\kiwiauthor
\date{January 2, 2027}
\subjclass[2020]{Primary 13H10; Secondary 13D40, 13E10}
\keywords{Hilbert function, Gorenstein algebra, unimodality, inverse system}

\begin{document}
\begin{abstract}
We prove that the Hilbert function of a standard graded Artinian Gorenstein algebra of embedding dimension at most four is unimodal in characteristic zero. A minimal counterexample produces a square-zero subspace spanned by binary forms in the inverse system, one on each general line. We bound its dimension by separating roots that sweep out projective space from those constrained to fixed surfaces. The result also gives unimodality of the $h$-vector of a standard graded Gorenstein ring of codimension at most four.
\end{abstract}
\maketitle

\input{argument}
\input{references}

\end{document}

%% file: argument.tex
\section{Introduction}

Which embedding dimensions force a Gorenstein Hilbert function
to be unimodal? For a standard graded Artinian Gorenstein algebra
$A$ of socle degree $e$, the perfect pairings
$A_j\times A_{e-j}\to A_e$ give symmetry of $a_j=\dim A_j$.
Unimodality is therefore equivalent to weak increase through
$\lfloor e/2\rfloor$. Stanley~\cite{Stanley} proved unimodality
in embedding dimension at most three and gave the counterexample
$(1,13,12,13,1)$. Examples of Bernstein and Iarrobino~\cite{BI},
Boij and Laksov~\cite{BL} and Boij~\cite{Boij} show that
nonunimodality occurs in every embedding dimension at least five.
This leaves embedding dimension four as the boundary case.

\begin{theorem}\label{th:uni}
Over any field of characteristic zero, every standard graded Artinian Gorenstein quotient of a polynomial ring in four variables has a unimodal Hilbert function.
\end{theorem}

The presentation may have linear relations. Equivalently, the theorem
covers embedding dimension $a_1\le4$.

For a standard graded ring $B$ of Krull dimension $d$, the
codimension is $\dim B_1-d$ and the $h$-vector consists of the
coefficients of $(1-z)^d\sum_{j\ge0}(\dim B_j)z^j$.

\begin{corollary}\label{cor:h}
Over a field of characteristic zero, the $h$-vector of every standard
graded Gorenstein ring of codimension at most four is unimodal.
\end{corollary}

\subsection{Earlier results}
Migliore, Nagel and Zanello~\cite[p.~2 and Remark~3.4]{ref1}
ask whether nonunimodal examples exist in codimension four.
They describe this as an open problem and cite, among others,
Stanley~\cite[p.~66]{CCA} and Valla~\cite[Problem~2.19]{Valla}.
Theorem~\ref{th:uni} answers it in characteristic zero.

A symmetric sequence is a Stanley--Iarrobino sequence
(\emph{SI-sequence}) if its first differences through the middle,
starting with $a_0-0$, form an $O$-sequence, the Hilbert function
of a standard graded algebra. These differences are nonnegative,
so the SI property implies unimodality. In codimension four
Iarrobino and Srinivasan~\cite{IS} obtained the SI property for
$a_2\le7$. Migliore, Nagel and Zanello~\cite[Theorems~3.3 and~4.1]{ref1}
gave a sufficient small-entry condition for unimodality and proved
the SI property for $a_4\le33$. Seo and Srinivasan~\cite[Theorem~1.1]{ref2}
proved unimodality when the defining ideal has a generator of
degree at most four. Migliore, Nagel and Zanello~\cite[Corollary~2.9]{MNZ}
also proved that in codimension four the Hilbert function is unimodal
through degree $i+1$ when the socle degree satisfies $e>(i^2+12i+2)/6$. The numbering in these three papers
follows the preprints.

Migliore and Favacchio~\cite[\S10.2.4 and
Conjecture~10.10]{MF} still list unimodality as open in 2025 and
conjecture the SI property in codimension four. The distinction matters.
In every codimension at least five there are unimodal Gorenstein
Hilbert functions without the SI property~\cite{MZ}.
In codimension four, the weak Lefschetz property would imply
unimodality but can fail, as in Ikeda's example with Hilbert function
$(1,4,10,10,4,1)$~\cite[Example~4.4]{Ikeda}, \cite[\S10.2.3]{MF}.
Log-concavity can also fail in codimension four~\cite[\S3]{Iarr}.

I posted a proof of Theorem~\ref{th:uni} in my GitHub repository on
\href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/3118f7bb258f845835585f45d39e18d87c3ec5cf/results/algebra-and-coding/r402-codimension-four-unimodality/PROOF.md}{14 December 2026}.
A separate note of 19 December~\cite{TwoCuts} proves that for two
general linear forms $L,M$ the quotient $A/(L,M)$ vanishes in
degrees above $\lfloor e/2\rfloor$ and that this bound is sharp
in embedding dimension four for every $e\ge2$. GitHub's activity log
records the merge of the unimodality proof on 14 December and
the push of the two-section note on 19 December.
The ancillary file \path{anc/chronology.json} contains both texts
and the activity records. The proof of unimodality also appears
in the Zenodo archive of 30 December~\cite{Archive}.

The abstract of Torregrosa Jiménez's preprint~\cite{TJ}, dated
21 December 2026, states both results, including sharpness.
It describes a similar argument in which a family of binary inverse
forms gives rise to a square-zero subspace of $A$ and the geometry
of the varying apolar divisors leads to incompatible dimension bounds.
At the time of writing, access to the full text on Zenodo is restricted,
so I could not assess the extent of the overlap beyond the abstract.

OpenAI Codex and Cinna Davis~\cite{Davis} give a proof of the SI
property using the two-section theorem, which they credit to
Torregrosa Jiménez~\cite{TJ}. As their source notes explain, they
use the characteristic-zero statement allowing linear relations
from another note of mine, also posted on 19 December~\cite{Archive},
together with ideas from its lifting identity and incidence argument.
That note also treats
sufficiently large positive characteristics. They adapt further
arguments from the work underlying~\cite{Pairs}. Farzan Ahmed
Hossain contributed the accompanying Lean proofs~\cite{Davis}.
The deduction of the SI property in Lean takes the two-section
theorem as a hypothesis.

Here we prove unimodality directly. Theorem~\ref{th:uni} and
Corollary~\ref{cor:h} make no assertion about the two-section
bound, the SI property or the Lefschetz properties.

\subsection{Outline}
Suppose $a_{i-1}>a_i$ before or at the middle and choose the
socle degree minimal. Set $k=e-i+1$ and let $S$ be the polynomial
ring in four variables. Cutting by two general linear forms gives
a functional on binary forms of degree $k$. As the two forms vary,
these functionals span a space $E\subset A_k^*\simeq A_{i-1}$.
Its products vanish, forcing $\dim E<\tfrac12\dim S_k$.

The roots of a minimal apolar equation for each functional lie on
the corresponding projective line. If a family of roots sweeps
out projective space, Taylor coefficients in the parameters of the
line give $\dim E\ge\tfrac12\dim S_k$. Otherwise all roots lie on
fixed surfaces. Restricting first to a plane and then to a line
bounds the annihilator of $E$. The resulting lower bound for
$\dim E$ contradicts an upper bound
from induction on the socle degree. The differentiation of
varying kernels also appears in the companion paper~\cite{Pairs}.

\section{A minimal counterexample and the square-zero span}\label{sec:minimal}

We may work over $\mathbb C$. Choose a finitely generated subfield of definition, embed it in $\mathbb C$ and extend scalars. The graded dimensions and the ranks expressing the Gorenstein pairings are unchanged. Write $S=\operatorname{Sym}(V^*)$ where $\dim V=4$. For $A=S/I$ of socle degree $e$ write $a_j=\dim A_j$. Suppose the theorem is false and take a counterexample of smallest $e$. By symmetry choose
\[
 1\le i\le\lfloor e/2\rfloor,\qquad a_{i-1}>a_i,\qquad k=e-i+1 .
\]
In particular $k\ge i+1$. We fix this counterexample and notation
through Section~\ref{sec:fixed}.

We follow the hyperplane reduction of Migliore, Nagel and
Zanello~\cite[proof of Theorem~3.1, (3.2)--(3.4)]{ref1}.
For a general linear form $L$, denote by
$p,c$ the Hilbert functions of $A/LA$ and the polar algebra
$S/(I:L)$ respectively. Multiplication by $L$ gives
$a_j=c_{j-1}+p_j$. Since $L$ is nonzero in $A$, precomposing
the socle functional with multiplication by $L$ gives perfect
pairings on the polar algebra of socle degree $e-1$.
Symmetry of $a$ and $c$ gives
\[
 0<a_{i-1}-a_i=a_k-a_{k-1}=c_{i-1}-c_i+p_k-p_{k-1}.
\]
Here $c_{i-1}\le c_i$, by minimality at the \emph{same} index $i$ if $2i<e$, and by symmetry if $2i=e$. Hence $p_k>p_{k-1}$. Multiplication by a second general linear form $M$
from degree $k-1$ to degree $k$ of $A/LA$ cannot be surjective.
Its cokernel gives $(S/(I,L,M))_k\ne0$.

Put $\lambda=\ker L\cap\ker M$, a general two-dimensional subspace of $V$. Select, rationally in $\lambda$, a nonzero
\[
 G_\lambda\in (S/(I,L,M))_k^*
     = A_k^*\cap\operatorname{Sym}^k\lambda\ \subset S_k^*.
\]
Such a selection exists by solving a linear system on a constant-rank open chart of $\operatorname{Gr}(2,V)$. Let $E$ be the span of the selected vectors over the general planes $\lambda$ (shrinking the nonempty open set does not change it). Identify $A_k^*$ with $A_{i-1}$ by a fixed perfect socle pairing.

Let $J\supset I$ be the homogeneous preimage of the annihilator of
$E$ in $A$, and let $h_l=\dim(S/J)_l$. In degree $k$, the
annihilator is the common kernel of the functionals in $E$,
so $h_k=\dim E$.

\begin{lemma}\label{lem:square}
The space $E$ satisfies $E^2=0$ in $A$ and
\begin{equation}\label{eq:half}
 \dim E<\tfrac12\dim S_k=\tfrac12\binom{k+3}3.
\end{equation}
\end{lemma}
\begin{proof}

Testing against degree $k-1$ shows that both $L$ and $M$
kill $G_\lambda$ in $A_{i-1}$. For two general planes, the two pairs of linear forms together span $S_1$. The product of the selected vectors is therefore killed by all linear forms. Its degree $2i-2$ is strictly below the socle, so it vanishes. The product is a rational function of the two planes, regular
on the product of our chosen open charts. It vanishes on a dense
set of pairs and hence on all pairs, including the diagonal.
Bilinearity gives $E^2=0$.

Thus $E\subset J_{i-1}/I_{i-1}$ and
\begin{equation}\label{eq:ann}
 \dim E+h_{i-1}\le a_{i-1}\le\dim S_{i-1}.
\end{equation}
To compare $h_{i-1}$ and $h_k$, pass to a monomial initial ideal
of $J$, which preserves the Hilbert function. Choose a uniform
monomial of degree $l+1$ and delete one of its $l+1$ factors
uniformly. A fixed monomial of exponent vector $\alpha$ in degree
$l$ has probability
\[
 \frac{\sum_{r=1}^4(\alpha_r+1)}{(l+1)\dim S_{l+1}}
 =\frac1{\dim S_l}
\]
of being obtained. Every divisor of a standard monomial is standard,
so $h_l/\dim S_l$ is nonincreasing. Put $z=\dim E/\dim S_k$.
Then $h_{i-1}\ge z\dim S_{i-1}$, and~\eqref{eq:ann} gives
\[
 z\le\frac{\dim S_{i-1}}{\dim S_{i-1}+\dim S_k}<\frac12
\]
since $k>i-1$.
\end{proof}

\section{Binary data and transverse jets}

For a general $\lambda$ let $b$ denote the least positive degree of a nonzero element in the binary apolar ideal of $G_\lambda$ in $\operatorname{Sym}(\lambda^*)$ (see~\cite{IK} for apolarity). This ideal in degree $n\le k$ consists of the forms $F$ for which $G_\lambda(FH)=0$ for all $H$ of degree $k-n$. We keep $b$ constant by shrinking the open set. The dimensions of the binary apolar quotient are
\begin{equation}\label{eq:binary}
 h^{\rm bin}_n=\min(n+1,b,k-n+1),\qquad b\le(k+2)/2 .
\end{equation}
Indeed they are symmetric by the product pairing. They begin with the full values through $b-1$ and are nonincreasing thereafter, since the dimension of a nonzero system of binary forms increases by at least one upon multiplication by all linear forms (dehomogenize and use the highest degree). Symmetry now gives \eqref{eq:binary}.

Fix a general $\lambda=U$, choose a complement $W$ in $V$, and parametrize nearby planes by graphs of $X:U\to W$. Consider the linear map from $S_k$ to germs at $X=0$ given by
\[
 F\longmapsto G_{\operatorname{graph} X}(F).
\]
Its rank is $\dim E$. Write $\mathcal T_n$ for the space of homogeneous degree-$n$ Taylor terms obtained from germs with all lower terms zero. Then $\dim E\ge\sum_{n=0}^k\dim \mathcal T_n$ by filtering the image by order of vanishing.
Indeed, the quotient of the terms vanishing to order at least $n$
by those vanishing to order at least $n+1$ identifies with
$\mathcal T_n$.

\begin{lemma}\label{lem:jet}
The space $E$ has dimension at least $\frac{k+2}2 b(k-b+2)$.
Consequently $b<(k+2)/4$.
\end{lemma}
\begin{proof}
Testing on $F(u,w)=H(u)Q(w)$, $\deg Q=n,\ \deg H=k-n$, gives germs vanishing to order at least $n$, with degree-$n$ term
\begin{equation}\label{eq:basic}
 G_U\big(H(u)Q(Xu)\big).
\end{equation}
On substituting $X=w\otimes\xi$ of rank at most one this becomes $Q(w)G_U(H\xi^n)$. As $H$ varies the latter factor has span dimension $h^{\rm bin}_n$ by polarization and the pairing in \eqref{eq:binary}. Thus \eqref{eq:basic} gives at least $(n+1)h^{\rm bin}_n$ dimensions, all killed by
\[
 \mathcal D=\partial_{X_{11}}\partial_{X_{22}}
            -\partial_{X_{12}}\partial_{X_{21}},
\]
since $\mathcal D$ kills each $Q(Xu)$ for fixed $u$. Summing these contributions over $n$ gives
\begin{equation}\label{eq:base}
 \Sigma_0=\sum_{n=0}^k(n+1)\min(n+1,b,k-n+1)
     =\frac{k+2}{2}b(k-b+2),
\end{equation}
where symmetry replaces the weight $n+1$ by its average
$(k+2)/2$ with $k-n+1$. The sum of the unweighted dimensions
is $2\sum_{j=1}^{b-1}j+b(k-2b+3)=b(k-b+2)$.
If $b\ge(k+2)/4$, then $b\le(k+2)/2$ gives
$b(k+2-b)\ge3(k+2)^2/16>(k+1)(k+3)/6$, contradicting
\eqref{eq:half}. Hence
\begin{equation}\label{eq:small}
 b<(k+2)/4 .
\end{equation}
\end{proof}

\section{Support points and a fixed surface part}

Lemma~\ref{lem:jet} gives $b<(k+2)/4$.
Hence~\eqref{eq:binary} gives a unique degree-$b$ apolar
equation up to scalar, with coefficients rational in $\lambda$. On the projective line $\mathbf P(\lambda)$ its roots have multiplicities $m_\nu$ summing to $b$. Work locally near a general $U$ on the Grassmannian, with the distinct roots separately labelled and analytic. This is possible by first taking the squarefree part over the rational function field, then avoiding its discriminant. The multiplicities are locally constant. Choose coordinates with all roots finite and write $u(t)=(1,t)$, so their representatives on the graph plane are
\[
 (u(t_\nu(X)),X u(t_\nu(X))).
\]
\begin{lemma}\label{lem:split}
For a general plane $\lambda$, the apolar divisor on $\mathbf P(\lambda)$
is the sum of the restriction of a fixed hypersurface divisor
$(P=0)$ and roots whose families dominate $\mathbf P(V)$.
We call the latter \emph{dominant roots}.
We allow $P=1$ for an empty fixed part. At each dominant root
the map from the local plane parameters to the point has rank
three. For every $F\in S_k$ we have
\begin{equation}\label{eq:support}
 G_{\operatorname{graph} X}(F)=
 \sum_\nu\sum_{j=0}^{m_\nu-1} c_{\nu j}(X)
 \left.\partial_t^j F\big(u(t),Xu(t)\big)\right|_{t=t_\nu(X)} .
\end{equation}
The coefficients are analytic and $c_{\nu,m_\nu-1}(0)\ne0$
at every root.
\end{lemma}
\begin{proof}
The derivative evaluations in~\eqref{eq:support} form a basis of the dual of the binary degree-$k$ quotient by the single equation of degree $b$, by univariate interpolation with multiplicities. The coefficients are analytic by elimination, and each $c_{\nu,m_\nu-1}$ is nonzero for a general plane $\lambda$. Otherwise deleting one copy of that root gives an apolar equation of smaller degree, or $G_\lambda=0$ if $b=1$.

We classify the roots by their algebraic families. The reduced root incidence over the open Grassmannian is finite étale after shrinking, and each component has dimension four. Its image in $\mathbf P(V)$ has closure of dimension at least two, since lines through one point have dimension two. If the closure is a surface, the component is dense in the full incidence of that irreducible surface with lines through its points. The latter is irreducible of dimension four, by the projective-plane fibres over the surface. Two components with the same surface would therefore have the same closure and coincide. Thus a general line meets that surface in exactly the roots belonging to this component, with one common multiplicity in the binary equation. A general line meets each such surface transversely and avoids intersections of distinct surfaces. Put $P$ equal to the product of their homogeneous defining equations taken to these multiplicities, with empty product $1$.

All other components dominate $\mathbf P(V)$. At a general root of any such component the point map has differential of rank three, by characteristic zero and generic smoothness, using the étale local coordinates above. In particular, writing
\[
 u_\nu=u(t_\nu(0)),\qquad \ell_\nu(X)=d t_\nu(0)[X],
\]
the linear form $\ell_\nu$ is independent of the two coordinates of $X u_\nu$. The three affine coordinates of the point have precisely those differentials. Each dominant point is off $P=0$ for a general plane $\lambda$.
\end{proof}

Let $s$ count the distinct dominant roots in a general fibre and
$\mu$ their total multiplicity. Then $\deg P=b-\mu$.

\section{Mixed jets in the presence of a dominant point}

\begin{proposition}\label{prop:dominant}
For the minimal counterexample fixed in Section~\ref{sec:minimal},
there are no dominant roots.
\end{proposition}
\begin{proof}
Suppose $s>0$.
Relabel the dominant roots $1,\ldots,s$. Fix $r\ge1$ and $n\le k$ with $n\ge2r+s-1$, and put
\[
 d=k-b+s-n-(s-1)r.
\]
If $d<0$ we use no test forms. Otherwise take $\deg Q=n-r$ and
$\deg H=d$, and test~\eqref{eq:support} on
\begin{equation}\label{eq:test}
 F(u,w)=P(u,w)\,Q(w)\,H(u)
 \prod_{\nu=1}^s (u_2-t_\nu(0)u_1)^{r+m_\nu-1}.
\end{equation}
This is homogeneous of degree $k$ since the product has degree $sr+\mu-s$. All the surface terms vanish identically because of $P$. At a dominant root, every $t$-derivative of $Q(Xu(t))$ is of order at least $n-r$ in $X$. The corresponding root factor in \eqref{eq:test} has order at least $r$ after at most $m_\nu-1$ differentiations in $t$ and evaluation at $t_\nu(X)$. Thus the germ vanishes below degree $n$. Only the highest derivative at each dominant point, with all its differentiations on that root factor, can contribute in degree $n$. The resulting element of $\mathcal T_n$ is
\begin{equation}\label{eq:mixed}
 \sum_{\nu=1}^s \tau_\nu H(u_\nu)\,Q(Xu_\nu)\,\ell_\nu(X)^r
\end{equation}
for nonzero constants $\tau_\nu$, by \eqref{eq:support}, distinctness and avoidance of $P=0$.

For a linear form $\ell(X)=\sum \ell_{ij}X_{ij}$ and a fixed $u=(u_1,u_2)$, the product rule gives
\[
 \mathcal D\big(Q(Xu)\ell(X)^r\big)
 =r(\partial_v Q)(Xu)\ell(X)^{r-1}
 +r(r-1)\det(\ell_{ij})Q(Xu)\ell(X)^{r-2},
\]
where $v=(u_1\ell_{22}-u_2\ell_{21},\,u_2\ell_{11}-u_1\ell_{12})$ and the second term is omitted for $r=1$. Thus $\mathcal D^{r+1}$ kills \eqref{eq:mixed}, and $\mathcal D^r$ sends it to
\[
 r!\sum_{\nu=1}^s \tau_\nu H(u_\nu)
        (\partial_{v_\nu}^r Q)(Xu_\nu).
\]
Here $v_\nu\ne0$ by the differential independence in Lemma~\ref{lem:split}. Each map $Q\mapsto\partial_{v_\nu}^r Q$ is onto the binary forms of degree $n-2r$. The summands indexed by distinct $\nu$ lie in independent spaces. On $X=w\otimes\xi$ they have factors $\xi(u_\nu)^{n-2r}$, independent by the Vandermonde determinant since $n-2r\ge s-1$. The values of $H$ on any $\min(s,d+1)$ of the points are arbitrary. Projecting to these summands and varying both $H$ and $Q$, the span thus has dimension at least
\begin{equation}\label{eq:increment}
 (n-2r+1)\min(s,d+1).
\end{equation}
These dimensions add to the earlier ones because $\mathcal D^r$ kills \eqref{eq:basic} and all terms obtained for smaller positive $r$ at this same $n$.

We now sum~\eqref{eq:increment} over $n$ and $r$. Put $\kappa=k-b$ and $l=n-2r$. Then $l\ge s-1$ and $d+1=\kappa-l+s+1-(s+1)r$. Conversely, positive contributions at these $l,r$ have $n\le k$ since $s\le b$. For each $l$ the successive contributions after division by $l+1$ are
\[
 \min(s,\kappa-l),\quad \min(s,\kappa-l-(s+1)),\quad\ldots
\]
stopping before nonpositive terms. Each complete group of $s+1$
units contributes $s$, and a final remainder contributes its full
size. Thus the additional rank is at least
\[
 \begin{aligned}
 \Sigma_1&=\sum_{l=s-1}^{\kappa-1}(l+1)\left(\kappa-l-\left\lfloor\frac{\kappa-l}{s+1}\right\rfloor\right)\\
 &\ge \tfrac12\left[\binom{\kappa+2}3-\kappa\binom{s}2\right].
 \end{aligned}
\]
For the inequality we used $s\ge1$ and
$\sum_{l=0}^{\kappa-1}(l+1)(\kappa-l)=\binom{\kappa+2}3$.
The omitted terms with $l<s-1$ total at most $\kappa\binom{s}2$.
Since $\binom{k+3}3-\binom{\kappa+2}3\le(b+1)\binom{k+2}2$
and $\kappa\binom{s}2\le k\binom b2$, we obtain
\[
\begin{aligned}
 2(\Sigma_0+\Sigma_1)-\binom{k+3}3
 &\ge (k+2)b(k-b+2)-(b+1)\binom{k+2}2-k\binom b2\\
 &=\frac{b-1}{2}\big[(k+2)(k-2b+1)-kb\big]\ge0 .
\end{aligned}
\]
The last sign follows from~\eqref{eq:small}. Even when $b=1$,
$\dim E\ge\Sigma_0+\Sigma_1$ contradicts the strict inequality
in Lemma~\ref{lem:square}.
\end{proof}

\section{All roots on fixed surfaces}\label{sec:fixed}

By Lemma~\ref{lem:split} and Proposition~\ref{prop:dominant},
$\deg P=b$ and $PE=0$. Indeed the restriction of $P$ to each
general line vanishes at every root to its full multiplicity in
\eqref{eq:support}. Since the degrees agree, this restriction is the
binary apolar equation up to a nonzero scalar. Thus $P\in J$. Set $R=S/(P)$ and
$N(l)=\dim R_l$, using zero for negative indices.

\begin{lemma}[Lifting through a general section]\label{lem:lift}
Let $B$ be a standard graded complex algebra admitting a linear
nonzerodivisor, and fix $T\subset B_l$. For a general linear
nonzerodivisor $Z$ put
\[
 T_j=\{v\in B_{l-j}:Z^jv\in T\},\qquad
 D_j=\operatorname{im}\big(T_j\to (B/ZB)_{l-j}\big).
\]
Then $\dim T=\sum_{j=0}^l\dim D_j$ and
$B_1D_j\subset D_{j-1}$ for $1\le j\le l$.
\end{lemma}

\begin{proof}
The kernel of $T_j\to D_j$ is $ZT_{j+1}$, with $T_{l+1}=0$.
Injectivity of multiplication by $Z$ gives the dimension formula
by telescoping. For the inclusion, choose $Z$ where the ranks of
all maps $B_{l-j}\to B_l/T$, $v\mapsto Z^j v\bmod T$, are
locally constant. Elimination extends any $v\in T_j$ to a rational
solution along $Z+\tau Y$ for any $Y\in B_1$. Differentiating
at $\tau=0$ gives $Z^{j-1}(jYv+Z\dot v)\in T$. Reduce
$jYv+Z\dot v\in T_{j-1}$ modulo $Z$ and divide by $j$.
\end{proof}

\begin{proposition}\label{prop:surface}
The image of the annihilator on the hypersurface satisfies
\begin{equation}\label{eq:surface}
 \dim\operatorname{im}(J_l\to R_l)\le\binom{b+1}3
 \qquad (0\le l\le k).
\end{equation}
\end{proposition}
\begin{proof}
\emph{The restriction to a line.}
On a general projective line $\mathbf P(\lambda)$ take an affine coordinate $t$ with all the roots finite. In
\[
 C=\mathbb C[t]/(P|_\lambda(1,t))
\]
the image of $J_k$ lies in the kernel of the functional \eqref{eq:support}, which contains \emph{no nonzero ideal}. Indeed each nonzero ideal contains the last nonzero power of the maximal ideal in at least one local factor, supported on that factor, and \eqref{eq:support} is nonzero on each of those one-dimensional socles. In a simple factor this means the entire factor. Dehomogenizations of $J_l$ lie in this same kernel, by multiplying by a suitable power of the dehomogenizing coordinate to reach degree $k$. Fixed-degree binary forms modulo the homogeneous restriction of $P$ embed into $C$, since the point at infinity is off the divisor.

We will use the following consequence in $C$. If a subspace $D$
contains no nonzero ideal and $0\ne D'\subset D$, then
$\dim(D'+tD')>\dim D'$. Otherwise $D'$ is stable under $t$, and
hence is itself an ideal.

\emph{The plane section.}
Fix $l\le k$. Apply Lemma~\ref{lem:lift} to
$T=\operatorname{im}(J_l\to R_l)$ and a general plane $Z=0$,
and denote the resulting subspaces of $R/ZR$ by $D_j$.
Restrict further to a general line in this plane and write
$F_j\subset C$ for the dehomogenized image of $D_j$.
Then $F_0$ contains no nonzero ideal, so $\dim F_0\le b-1$.
Linear forms on the line dehomogenize to the span of $1,t$.
Thus $F_j+tF_j\subset F_{j-1}$ for $j\ge1$. In particular
$F_j\subset F_0$. Strict enlargement for each nonzero $F_j$
now gives $\dim F_j\le\max(0,b-1-j)$.

\emph{The line section of the plane curve.}
With the plane fixed, apply Lemma~\ref{lem:lift} to each
$D_j\subset(R/ZR)_{l-j}$ using the linear equation of the line.
The plane and line avoid
containing components of the respective hypersurfaces, so each
equation is a nonzerodivisor even for repeated factors of $P$.
For a general plane the open conditions on the line
in~\eqref{eq:support} hold on a dense open set of lines in that
plane. Intersecting it with the finitely many dense open sets
imposing the rank conditions for the fixed $D_j$ gives a single
line for which all applications of the lemma are valid.

Write $F_{j,a}$ for the second family of images after embedding
the line sections in $C$. Now $F_{j,0}=F_j$, and
$F_{j,a}+tF_{j,a}\subset F_{j,a-1}$ for $a\ge1$. The same
strict enlargement argument gives
$\dim F_{j,a}\le\max(0,b-1-j-a)$. Therefore
\[
 \dim D_j=\sum_{a=0}^{l-j}\dim F_{j,a}
 \le\begin{cases}\binom{b-j}2& j<b-1,\\0&j\ge b-1.\end{cases}
\]
Summing over $j$ in the first application gives
$\dim T\le\sum_{v=2}^b\binom v2=\binom{b+1}3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:uni}]
Proposition~\ref{prop:dominant} reduces the minimal counterexample
to the fixed hypersurface considered in Proposition~\ref{prop:surface}.
As $P\in J$, \eqref{eq:surface} gives
\begin{equation}\label{eq:lower}
 \dim E=h_k\ge N(k)-\binom{b+1}3 .
\end{equation}
On the other hand project $E\subset A_{i-1}$ to $(A/PA)_{i-1}$. Its image has dimension at most $\binom{b+1}3$ by \eqref{eq:surface}, since $E\subset J_{i-1}/I_{i-1}$.

The kernel of $E\to(A/PA)_{i-1}$ lies in $(0:P)\cap PA$ in degree $i-1$. Put $l=i-1-b$. For $l<0$ or $P\in I$ it is zero. Otherwise set $A'=S/(I:P)$, $A''=S/(I:P^2)$, writing $a',a''$ for their Hilbert functions (the unit-ideal quotient has zero function). Multiplication by $P$ identifies $A'_l$ with $(PA)_{i-1}$.
Under this identification the elements killed by another $P$
correspond to the kernel of $A'_l\to A''_l$, of dimension
$a'_l-a''_l$. When $A''$ is nonzero it is Gorenstein of socle degree $e-2b$, and $2l\le e-2b$. Minimality of $e$ thus gives $a''_l\ge a''_{l-b}$, using zero in negative degree. The image of multiplication by $P$ from $A'_{l-b}$ to $A'_l$
has dimension $a''_{l-b}$. Consequently the dimension of the original
projection kernel is at most
\[
 a'_l-a''_l\le a'_l-a''_{l-b}=\dim(A'/PA')_l\le N(l).
\]
Multiplication by a general linear nonzerodivisor shows that $N$
is nondecreasing. As $k\ge i+1$, we have $l\le k-b-2$. Adding
the image and kernel bounds and comparing with~\eqref{eq:lower}
therefore gives
\[
 N(k)-N(k-b-2)\le 2\binom{b+1}3 .
\]
For $j\ge b$ the hypersurface formula
$N(j)=\binom{j+3}3-\binom{j-b+3}3$ gives
$N(j)-N(j-1)=b(j-(b-3)/2)$. By~\eqref{eq:small} we have
$k\ge4b-1$, so this applies throughout the sum
\[
 N(k)-N(k-b-2)=\sum_{j=k-b-1}^k b\big(j-(b-3)/2\big)
 =b(b+2)(k-b+1)>2\binom{b+1}3 .
\]

This contradiction eliminates the minimal counterexample.
\end{proof}

\section{The Hilbert numerator}

\begin{proof}[Proof of Corollary~\ref{cor:h}]
Since the field is infinite, we can take a general linear system of parameters. It is a regular sequence
since a Gorenstein ring is Cohen--Macaulay. The quotient is Artinian
Gorenstein and has embedding dimension equal to the original
codimension. Each linear reduction multiplies the Hilbert series
by $1-z$, so the Hilbert function of this quotient is precisely the
original $h$-vector. Apply Theorem~\ref{th:uni}.
\end{proof}

Thus the unimodality conjecture of Hibi and Stanley~\cite{Log,Hibi},
as formulated in~\cite[Conjecture~1.1]{ref1}, holds for standard
graded Gorenstein domains of codimension at most four in
characteristic zero. In higher codimension it can fail even over $\mathbb Q$.
Hibi and Miyashita~\cite[Theorems~0.1 and~0.2]{HM} construct
two-dimensional Gorenstein domains with nonunimodal $h$-vectors
in codimensions $453$ and $33$, respectively.

%% file: references.tex
\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
Theorem~\ref{th:uni} and Corollary~\ref{cor:h} were checked with
Lean 4.35.0 and Mathlib v4.35.0 (commit \texttt{56a00585}).
In \path{KiwiLean.R402}, the proof of
\path{homogeneous_idealQuotient_hilbert_unimodal} derives the perfect
socle pairings from self-injectivity of the Artinian quotient.
The proof of \path{hvector_unimodal_of_gorenstein} constructs a
regular linear reduction and identifies its Hilbert function with the
$h$-vector. These proofs use only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. They make no claim about the SI or Lefschetz
properties. The Lean sources
include an adaptation of \href{https://github.com/anthropics/fermats-last-theorem/tree/6e837e75355538c7f80bab5b956861e86c4eacc2}{Anthropic's proof of Macaulay growth}
under the Apache~2.0 licence.

To accommodate Hexagon's file-count limit, the Lean sources are stored
as JSON data in \path{anc/formalization/sources.json}. Running
\texttt{python3 anc/replay.py} from the extracted ZIP's root directory
automatically reconstructs the original source files, verifies their
SHA-256 checksums and replays the proofs.

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2 and Claude Opus 5.6
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the theorem and corollary in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par

%% file: main.bbl
\begin{references}
\bibitem{TwoCuts}
A.~Vázquez Velasco, \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/c94a228ff14a9cb1dccca69965a10b5676d56cc7/research/major-open-problems-2026-12-16/algebra/codimension-four-gorenstein-sharp-second-reduction-number.md}{The sharp second reduction number in codimension four}, research note, 19 December 2026.

\bibitem{TJ}
J.~Torregrosa Jiménez, Gorenstein Hilbert functions in codimension four are unimodal, Zenodo, 21 December 2026. \doiref{10.5281/zenodo.25493846}.

\bibitem{Davis}
OpenAI Codex and C.~Davis, \href{https://github.com/1337isnot1337/solved-conjectures/blob/d8d67664cf67339a1034140ebc59287a088f9fa5/results/gorenstein-four-si/README.md}{The Stanley--Iarrobino property in codimension four}, \emph{Solved conjectures}, 27 December 2026, revised 29 December. See the \href{https://github.com/1337isnot1337/solved-conjectures/blob/d8d67664cf67339a1034140ebc59287a088f9fa5/results/gorenstein-four-si/AUDIT.md}{source notes} and
\href{https://github.com/1337isnot1337/solved-conjectures/blob/d8d67664cf67339a1034140ebc59287a088f9fa5/results/gorenstein-four-si/FORMALIZATION.md}{formalization notes}.

\bibitem{ref1}
J. C.~Migliore, U.~Nagel and F.~Zanello, A characterization of Gorenstein Hilbert functions in codimension four with small initial degree, \emph{Math. Res. Lett.} \textbf{15} (2008), 331--349. \doiref{10.4310/mrl.2008.v15.n2.a11}. \arxivref{math/0703901}.

\bibitem{ref2}
S.~Seo and H.~Srinivasan, On unimodality of Hilbert functions of Gorenstein Artin algebras of embedding dimension four, \emph{Comm. Algebra} \textbf{40} (2012), 2893--2905. \doiref{10.1080/00927872.2011.587216}. \arxivref{1011.2732}.

\bibitem{MNZ}
J.~Migliore, U.~Nagel and F.~Zanello, Bounds and asymptotic minimal growth for Gorenstein Hilbert functions, \emph{J. Algebra} \textbf{321} (2009), 1510--1521. \doiref{10.1016/j.jalgebra.2008.11.026}. \arxivref{0801.1569v2}.

\bibitem{MF}
J.~C.~Migliore and G.~Favacchio, Lefschetz properties in algebra, geometry and combinatorics: notes for the preparatory school, \emph{Ann. Univ. Paedagog. Crac. Stud. Math.} \textbf{24} (2025), 49--141. \doiref{10.2478/aupcsm-2025-0002}.

\bibitem{MZ}
J.~Migliore and F.~Zanello, Unimodal Gorenstein $h$-vectors without the Stanley--Iarrobino property, \emph{Comm. Algebra} \textbf{46} (2018), 2054--2062. \doiref{10.1080/00927872.2017.1372457}.

\bibitem{Ikeda}
H.~Ikeda, Results on Dilworth and Rees numbers of Artinian local rings, \emph{Japan. J. Math.} (N.S.) \textbf{22} (1996), 147--158. \doiref{10.4099/math1924.22.147}.

\bibitem{Iarr}
A.~Iarrobino, Log-concave Gorenstein sequences, \emph{J. Commut. Algebra} \textbf{16} (2024), 25--36. \doiref{10.1216/jca.2024.16.25}. \arxivref{2207.10753v4}.

\bibitem{BI}
D.~Bernstein and A.~Iarrobino, A nonunimodal graded Gorenstein Artin algebra in codimension five, \emph{Comm. Algebra} \textbf{20} (1992), 2323--2336.

\bibitem{IK}
A.~Iarrobino and V.~Kanev, \emph{Power Sums, Gorenstein Algebras, and Determinantal Loci}, Lecture Notes in Mathematics \textbf{1721}, Springer, 1999.

\bibitem{Stanley}
R.~P.~Stanley, Hilbert functions of graded algebras, \emph{Adv. Math.} \textbf{28} (1978), 57--83.

\bibitem{Boij}
M.~Boij, Graded Gorenstein Artin algebras whose Hilbert functions have a large number of valleys, \emph{Comm. Algebra} \textbf{23} (1995), 97--103.

\bibitem{BL}
M.~Boij and D.~Laksov, Nonunimodality of graded Gorenstein Artin algebras, \emph{Proc. Amer. Math. Soc.} \textbf{120} (1994), 1083--1092.

\bibitem{IS}
A.~Iarrobino and H.~Srinivasan, Artinian Gorenstein algebras of embedding dimension four: components of $\mathbb{P}\mathrm{Gor}(H)$ for $H=(1,4,7,\ldots,1)$, \emph{J. Pure Appl. Algebra} \textbf{201} (2005), 62--96. \doiref{10.1016/j.jpaa.2004.12.015}.

\bibitem{CCA}
R.~P.~Stanley, \emph{Combinatorics and Commutative Algebra}, second ed., Birkhäuser, 1996.

\bibitem{Log}
R.~P.~Stanley, Log-concave and unimodal sequences in algebra, combinatorics, and geometry, \emph{Ann. New York Acad. Sci.} \textbf{576} (1989), 500--535. \doiref{10.1111/j.1749-6632.1989.tb16434.x}.

\bibitem{Valla}
G.~Valla, Problems and results on Hilbert functions of graded algebras, in \emph{Six Lectures on Commutative Algebra}, Birkhäuser, 1998, 293--344.

\bibitem{Hibi}
T.~Hibi, Flawless $O$-sequences and Hilbert functions of Cohen--Macaulay integral domains, \emph{J. Pure Appl. Algebra} \textbf{60} (1989), 245--251. \doiref{10.1016/0022-4049(89)90085-6}.

\bibitem{HM}
T.~Hibi and S.~Miyashita, Counterexamples to the unimodality conjecture for $h$-vectors of standard graded Gorenstein domains, preprint (2026), \arxivref{2612.20699v2}.

\bibitem{Pairs}
A.~V\'azquez Velasco, Two-entry projections and least tails of Gorenstein Hilbert vectors, companion manuscript in \emph{kiwi-math-slopdrop}, version 4.0.0, \path{papers/pdf/hilbert-projections.pdf}, Zenodo, 2026. \doiref{10.5281/zenodo.25844374}.

\bibitem{Archive}
A.~V\'azquez Velasco, \emph{kiwi-math-slopdrop},
version 3.0.0, Zenodo, 2026. Entry R402,
\path{results/algebra-and-coding/r402-codimension-four-unimodality/PROOF.md}
and \path{supporting/codimension-four-gorenstein-unimodality-high-characteristic.md} in the same directory. \doiref{10.5281/zenodo.25792506}.
\end{references}
